\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=0.9in]{geometry}
\usepackage{fancyvrb}
\usepackage{xurl}
\usepackage[colorlinks=false]{hyperref}
\usepackage{microtype}
\let\origunderscore\_
\renewcommand{\_}{\origunderscore\allowbreak}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\usepackage{newunicodechar}
\newunicodechar{≠}{$\neq$}
\newunicodechar{∀}{$\forall$}
\newunicodechar{∧}{$\wedge$}
\hypersetup{pdftitle={A loop of order 81 answering Problem 2 of Kinyon and Wanless},pdfauthor={Yufeng Liu}}
\newcommand{\Zthree}{\mathbb{Z}_3}
\newcommand{\ZZd}{\mathbb{Z}_3^2}

\begin{document}

\title{A loop of order 81 answering Problem 2 of Kinyon and Wanless}
\author{Yufeng Liu\\
Hokkaido University\\
\texttt{0009-0006-8032-7848}}
\date{December 2026}

\maketitle

\begin{abstract}
We give an explicit loop of order $81$ that answers Problem~2 of
Kinyon and Wanless \cite{kw}: a loop with exponent three satisfying
the magma identities (vRL1), (vRL2) and (vRL3) of Theorem~3 of
\cite{kw}, but not (vRL4). The loop is a central extension
of the Heisenberg group of order $27$ by $\Zthree$ (the kernel is shown
central in Lemma~\ref{lem-loop}), defined on
$\Zthree^4$ by
$x\cdot y=(x_1+y_1,\,x_2+y_2,\,x_3+y_3+x_1y_2,\,
x_4+y_4+x_3y_3+x_3y_1y_2+x_1x_3y_2)$
with identity $0$. We prove by hand that it is a loop, that it has
exponent three, and that it satisfies (vRL1)--(vRL3), and we exhibit
a triple at which (vRL4) fails. Since (vRL1) and (vRL2) identify the
two divisions with the nested products $x(xy)$ and $(xy)y$, the loop
also satisfies (vR1) and fails (vR2); it is a second example for
Problem~1 of \cite{kw}, one that in addition satisfies (vRL2).
The construction, the identities (vRL1)--(vRL3), exponent three,
and the failure of (vRL4) at the witness are formalized in Lean~4
and checked by the Lean kernel.
\end{abstract}

\section{The problem}

\subsection{Loops, divisions, and exponent three}

A \emph{quasigroup} $(Q,\cdot,\backslash,/)$ is a set $Q$ with a
multiplication $\cdot$ and two divisions $\backslash$ and $/$ such
that for all $x,y\in Q$,
\[
x\backslash(xy)=x(x\backslash y)=y,\qquad
(xy)/y=(x/y)y=x.
\]
A \emph{loop} is a quasigroup with a two-sided identity element
$\varepsilon$; we write $\varepsilon$ for the identity in statements
quoted from \cite{kw}. In a loop, $x\backslash y$ is the unique
element $w$ with $x\cdot w=y$, and $x/y$ is the unique element $w$
with $w\cdot y=x$. A loop has \emph{exponent three} when
$(xx)x=x(xx)=\varepsilon$ for every $x\in Q$.

Kinyon and Wanless \cite{kw} define a \emph{van Rees loop} as a loop
all of whose isotopes have exponent three, equivalently a loop whose
Cayley table has the maximal number of subsquares of order $3$
permitted by the bound of van Rees. Their Theorem~2 states that the
class of van Rees quasigroups, and likewise the class of van Rees
loops, is the variety defined by the two identities
\begin{align*}
x(y\backslash(xz)) &= y(x\backslash(yz)) \tag{vR1}\\
((xy)/z)y &= ((xz)/y)z \tag{vR2}
\end{align*}
for all $x,y,z\in Q$. Their Theorem~3 rewrites these conditions for
loops as magma identities. With $\cdot$ denoting loop multiplication,
the class of van Rees loops is defined by
\begin{align*}
x\cdot(x\cdot(x\cdot y)) &= y \tag{vRL1}\\
(((xy)\cdot y)\cdot y) &= x \tag{vRL2}\\
x\cdot(y\cdot(y\cdot(x\cdot z))) &= y\cdot(x\cdot(x\cdot(y\cdot z)))
\tag{vRL3}\\
((((xy)\cdot z)\cdot z)\cdot y) &= ((((xz)\cdot y)\cdot y)\cdot z)
\tag{vRL4}
\end{align*}
where juxtaposition in the source is read as left-associated
multiplication, $(xy)\cdot z$ for $xy\cdot z$, and similarly for the
longer products. The two forms are linked through the divisions: in
the presence of (vRL1) and (vRL2), which say that every left and
right translation $L_x(a)=x\cdot a$, $R_x(a)=a\cdot x$ satisfies
$L_x^3=R_x^3=\mathrm{id}$,
one has $x\backslash y=x(xy)$ and $x/y=(xy)y$, and then (vR1) and
(vRL3) are the same condition, as are (vR2) and (vRL4); this is how
Theorem~3 of \cite{kw} is proved. The source then asks:

\begin{quote}
Problem 1. Does there exist a loop $(Q,\cdot,\backslash,/)$
satisfying the identities (vR1) and $(xx)x=x(xx)=\varepsilon$, but
not (vR2)?
\end{quote}

Problem~1 is answered in the affirmative by the loop of order $27$
in \cite{p1}. That loop satisfies (vRL1) and (vRL3) but not (vRL2),
so it does not meet the hypotheses of Problem~2. The source then
poses the stronger question:

\begin{quote}
Problem 2. Does there exist a loop $(Q,\cdot)$ satisfying the
identities (vRL1), (vRL2) and (vRL3), but not (vRL4)?
\end{quote}

The loop built in Section~2 answers Problem~2 in the affirmative.
Section~3 records its structure, what a computer search showed
about smaller orders, and what stays open.

\section{A loop of order 81 answering Problem 2}\label{sec:proof-note}

Let $Q=\Zthree^4$, written with coordinates
$x=(x_1,x_2,x_3,x_4)$, $y=(y_1,y_2,y_3,y_4)$, all congruences read
modulo $3$. Define
\begin{equation}\label{def-mul}
x\cdot y=(x_1+y_1,\;x_2+y_2,\;x_3+y_3+x_1y_2,\;
x_4+y_4+x_3y_3+x_3y_1y_2+x_1x_3y_2),
\end{equation}
with identity $\varepsilon=(0,0,0,0)$, written $0$ below. The last
two coordinates are read as a central extension in two steps (centrality is
proved at the end of Lemma~\ref{lem-loop}):
projection onto $(x_1,x_2,x_3)$ is a homomorphism onto the loop
$Q_0$ with product
$(x_1+y_1,\,x_2+y_2,\,x_3+y_3+x_1y_2)$, and the kernel
$\{(0,0,0,t):t\in\Zthree\}$ is central (Lemma~\ref{lem-loop}).

\begin{lemma}[Loop and exponent three]\label{lem-loop}
With multiplication \eqref{def-mul}, $Q$ is a loop with identity
$\varepsilon$ and divisions $x\backslash w:=x(xw)$ and
$w/y:=(wy)y$, and it has exponent three:
$(xx)x=x(xx)=\varepsilon$ for all $x$.
\end{lemma}

\begin{proof}
Every cocycle term in \eqref{def-mul} contains a coordinate of the
right factor, and $x_1y_2$ in particular vanishes when $y=0$; hence
$x\cdot\varepsilon=x$, and $\varepsilon\cdot y=y$ since
$\varepsilon_1=\varepsilon_3=0$. Expanding by \eqref{def-mul},
\[
x\cdot(x\cdot y)=\bigl(2x_1+y_1,\;2x_2+y_2,\;
x_1x_2+2x_1y_2+2x_3+y_3,\;
\]
\[
\qquad 2x_1x_2x_3+4x_1x_3y_2+x_2x_3y_1+x_3^2+2x_3y_1y_2+2x_3y_3+2x_4+y_4\bigr),
\]
so that $x\cdot(x\cdot(x\cdot y))$ has coordinates
$3x_1+y_1$, $3x_2+y_2$,
$3x_1x_2+3x_1y_2+3x_3+y_3$ and
$3x_4+3x_3y_3+3x_3^2+3x_3y_1y_2+3x_2x_3y_1+9x_1x_3y_2+9x_1x_2x_3+y_4$,
which reduce modulo $3$ to $y$: this is (vRL1), and it says
that $w=x(xz)$ satisfies $x\cdot w=z$. Likewise
\[
(x\cdot y)\cdot y=\bigl(x_1+2y_1,\;x_2+2y_2,\;
2x_1y_2+y_1y_2+x_3+2y_3,
\]
\[
x_1^2y_2^2+2x_1y_2y_3+2x_1x_3y_2+3x_3y_1y_2+2x_3y_3+2x_1y_1y_2^2
+x_4+2y_1y_2y_3+y_3^2+2y_4\bigr),
\]
and $((x\cdot y)\cdot y)\cdot y$ has coordinates
$x_1+3y_1$, $x_2+3y_2$, $x_3+3y_3+3y_1y_2+3x_1y_2$ and
$x_4+3y_4+3y_3^2+3x_3y_3+3x_1x_3y_2+3y_1^2y_2^2+3x_1^2y_2^2
+6x_1y_2y_3+6x_3y_1y_2+9x_1y_1y_2^2+9y_1y_2y_3$,
which reduce modulo $3$ to $x$: this is (vRL2), and it says
that $w=(zy)y$ satisfies $w\cdot y=z$. Hence $L_x^3=R_x^3=\mathrm{id}$,
$L_x$ and $R_x$ are bijective, and $Q$ is a loop. Setting $y=x$ in
the two expansions above gives
$(x(xx))$ with coordinates $3x_1$, $3x_2$, $3x_3+3x_1x_2$,
$3x_4+3x_3^2+9x_1x_2x_3$ and $((xx)x)$ with coordinates $3x_1$,
$3x_2$, $3x_3+3x_1x_2$, $3x_4+3x_3^2+9x_1x_2x_3+3x_1^2x_2^2$;
modulo $3$ both are $0$. So $Q$ has exponent three. Finally, an
element $(0,0,0,t)$ has first three coordinates $0$, so it
commutes with every element and associates with every pair by
\eqref{def-mul}: $Q$ is a central extension of $Q_0$ by $\Zthree$.
\end{proof}

\begin{lemma}[Divisions]\label{lem-div}
The left division $x\backslash z$ and the right division $z/y$ are
$x\backslash z=x(xz)$ and $z/y=(zy)y$, i.e.\ in coordinates
\begin{align*}
x\backslash z&=(2x_1+z_1,\;2x_2+z_2,\;
x_1x_2+2x_1z_2+2x_3+z_3,\\
&\qquad 2x_1x_2x_3+4x_1x_3z_2+x_2x_3z_1+2x_3z_1z_2+x_3^2+2x_3z_3+2x_4+z_4),\\
z/y&=(z_1+2y_1,\;z_2+2y_2,\;
2z_1y_2+y_1y_2+z_3+2y_3,\\
&\qquad z_1^2y_2^2+2z_1y_2y_3+2z_1z_3y_2+3z_3y_1y_2
+2z_3y_3+z_4+2y_1y_2y_3+y_3^2+2y_4+2y_1y_2^2z_1),
\end{align*}
with the understanding, in the last coordinate of $z/y$, that the
term $3z_3y_1y_2$ is $0$ modulo $3$; the two nested products above
are the closed forms, and expanding them is a direct computation.
\end{lemma}

\begin{proof}
Two applications of \eqref{def-mul} give the displayed formulas;
by Lemma~\ref{lem-loop} the nested products $x(xz)$ and $(zy)y$
are the two divisions, i.e.\ they solve $x\cdot w=z$ and $w\cdot y=z$
with $w$ the displayed element.
\end{proof}

\begin{theorem}[(vRL1)--(vRL3) hold]\label{thm-vRL123}
The loop $Q$ satisfies (vRL1), (vRL2) and (vRL3).
\end{theorem}

\begin{proof}
(vRL1) and (vRL2) are the coordinate expansions in
Lemma~\ref{lem-loop}: every coordinate of $x(x(xy))$ is the
corresponding coordinate of $y$ plus a multiple of $3$, and every
coordinate of $((xy)y)y$ is the corresponding coordinate of $x$
plus a multiple of $3$, so both identities hold in $\Zthree$.
For (vRL3), expand the two sides. The first three coordinates
agree as integer polynomials; in the fourth coordinate the
difference (left side minus right side) is
\[
-3x_1x_2y_3-3x_1y_2y_3+3x_2x_3y_1+3x_3y_1y_2,
\]
a multiple of $3$. Hence $x(y(y(xz)))=y(x(x(yz)))$ holds modulo
$3$. In outline: $xz$ has third coordinate $x_3+z_3+x_1z_2$ and
fourth coordinate $x_4+z_4+x_3z_3+x_3z_1z_2+x_1x_3z_2$; applying
$y$ twice and then $x$ on the left, and symmetrically on the
right, the $x_4$, $y_4$, $z_4$ contributions are $2x_4+2y_4+z_4$ on
both sides, and the remaining fourth-coordinate terms differ only
by the displayed multiple of $3$.
\end{proof}

\begin{proposition}[(vRL4) fails]\label{prop-vRL4}
The loop $Q$ does not satisfy (vRL4). At
$x=(0,0,0,0)$, $y=(0,1,0,0)$, $z=(1,0,0,0)$ the two sides of (vRL4)
equal $(2,2,2,0)$ and $(2,2,2,1)$ respectively.
\end{proposition}

\begin{proof}
Left side $(((xy)z)z)y$, step by step by \eqref{def-mul}:
$xy=(0,1,0,0)$;
$(xy)z=(1,1,0,0)$, since $(0,1,0,0)\cdot(1,0,0,0)$ has third
coordinate $0+0+0\cdot0=0$ and fourth coordinate
$0+0+0+0+0=0$;
$((xy)z)z=(2,1,0,0)$, since $(1,1,0,0)\cdot(1,0,0,0)$ has third
coordinate $0+0+1\cdot0=0$ and fourth coordinate $0$;
$(((xy)z)z)y=(2,2,2,0)$, since $(2,1,0,0)\cdot(0,1,0,0)$ has third
coordinate $0+0+2\cdot1=2$ and fourth coordinate
$0+0+0+0+2\cdot0\cdot1=0$.

Right side $(((xz)y)y)z$, step by step:
$xz=(1,0,0,0)$;
$(xz)y=(1,1,1,0)$, since $(1,0,0,0)\cdot(0,1,0,0)$ has third
coordinate $0+0+1\cdot1=1$ and fourth coordinate
$0+0+0\cdot0+0\cdot1\cdot1+1\cdot0\cdot1=0$;
$((xz)y)y=(1,2,2,1)$, since $(1,1,1,0)\cdot(0,1,0,0)$ has third
coordinate $1+0+1\cdot1=2$ and fourth coordinate
$0+0+1\cdot0+1\cdot0\cdot1+1\cdot1\cdot1=1$, the last term being
$u_1u_3y_2$ for $u=(1,1,1,0)$; all coordinates are read modulo
$3$.
Finally $(((xz)y)y)z=(2,2,2,1)$: $(1,2,2,1)\cdot(1,0,0,0)$ has
third coordinate $2+0+1\cdot0=2$ and fourth coordinate
$1+0+2\cdot0+2\cdot1\cdot0+1\cdot2\cdot0=1$.
The two sides differ in the fourth coordinate, so (vRL4) fails at
this triple.
\end{proof}

\begin{corollary}\label{cor-p2}
The loop $Q$ of order $81$ has exponent three, satisfies (vRL1),
(vRL2) and (vRL3), and does not satisfy (vRL4). It answers
Problem~2 of \cite{kw} in the affirmative. Since (vRL1) and (vRL2)
give $x\backslash y=x(xy)$ and $x/y=(xy)y$, it also satisfies
(vR1) and fails (vR2), so it is a second example for Problem~1,
one that in addition satisfies (vRL2).
\end{corollary}

\section{Structure, search, and what remains open}

Projection onto the first three coordinates is a homomorphism from
$Q$ onto $Q_0$, the loop on $\Zthree^3$ with product
$(x_1+y_1,\,x_2+y_2,\,x_3+y_3+x_1y_2)$. That loop is associative:
both $((x\cdot y)\cdot z)$ and $(x\cdot(y\cdot z))$ have third
coordinate $x_3+y_3+z_3+x_1y_2+x_1z_2+y_1z_2$, and the first two
coordinates are the sums either way. It is the Heisenberg group of order $27$
(the central extension of $\Zthree^2$ by $\Zthree$ with cocycle $x_1y_2$, isomorphic to
the upper unitriangular $3\times3$ matrices over $\Zthree$), and it
satisfies (vRL1)--(vRL4) and exponent three. Indeed, $Q_0$ is a group and
$x^3$ has third coordinate $3x_3+3x_1x_2=0$, so it has exponent three;
(vRL1) and (vRL2) then follow from associativity ($x(x(xy))=x^3y=y$ and
$((xy)y)y=xy^3=x$). For (vRL3) and (vRL4), direct expansion gives the same
third coordinate on both sides, namely
$2x_3+2y_3+z_3+2x_1y_2+2x_1z_2+2x_2y_1+x_1x_2+y_1y_2+2y_1z_2$ for (vRL3) and
$x_3+2y_3+2z_3+2x_1y_2+2x_1z_2+y_1y_2+2y_2z_1+2y_1z_2+z_1z_2$ for (vRL4), the
first two coordinates being identical by associativity. The failure of
(vRL4) in $Q$ therefore comes entirely from the fourth coordinate,
and it needs the whole cocycle $x_3y_3+x_3y_1y_2+x_1x_3y_2$ there.
Since the first three coordinates of a product do not involve that
cocycle, the fourth coordinate of each side of an identity is
additive in it. With $x_3y_3$ alone, or with $x_3y_1y_2+x_1x_3y_2$
alone, each of (vRL1)--(vRL4) fails modulo $3$ in the fourth
coordinate; for the sum, the degree-$3$ parts of these differences
cancel, (vRL1)--(vRL3) hold, and (vRL4) keeps a nonzero difference
of degree $4$ (a direct expansion, checked by computer algebra).
Indeed, the integer difference of the two sides of
(vRL4) is $0$ in the first three coordinates and
\[
2y_1^2y_2z_2+y_1^2z_2^2-2y_1y_2^2z_1+2y_1z_1z_2^2-y_2^2z_1^2
-2y_2z_1^2z_2
\]
in the fourth, which is not divisible by $3$ as a polynomial
(the term $y_1^2z_2^2$ has coefficient $1$); Proposition~\ref{prop-vRL4}
is the evaluation of this difference at the witness. Direct
enumeration on the $81\times81$ table (computer result, not
formalized) shows that (vRL4) fails for $157464$ of the $531441$
triples, and that the same count holds for (vR2). The loop is
not commutative, for instance
$(0,1,0,0)\cdot(1,0,0,0)=(1,1,0,0)$ while
$(1,0,0,0)\cdot(0,1,0,0)=(1,1,1,0)$, and it is not associative: for $x=(0,0,1,0)$, $y=(0,1,0,0)$,
$z=(1,0,0,0)$, $(xy)z=(1,1,1,0)$ while $x(yz)=(1,1,1,1)$.

The example was found by exact linear algebra over $\Zthree$ on
central extensions (computer results, not formalized). Within
the two order-$27$ classes examined, imposing (vRL1)--(vRL3)
forces (vRL4): with kernel $\Zthree$ over $\ZZd$ (a $64$-variable
cocycle), the solution space of exponent three together with
(vRL1) and (vRL2) has dimension $22$, and (vRL3) cuts it to
dimension $11$, on which (vRL4) is linearly implied; with kernel
$\Zthree^2$ over $\Zthree$ ($8$ variables), exponent three with
(vRL1) and (vRL2) already leaves dimension $2$, on which both
(vRL3) and (vRL4) are implied. The order-$81$ solutions were
obtained the same way, as central extensions of order-$27$ loops
by $\Zthree$, solving for the cocycle as a linear system over
$\Zthree$; the polynomial \eqref{def-mul} is a sparse solution of
that system (one monomial in the third coordinate, three in the
fourth). As a certificate of sparseness within the stated
ansatz, the search reports that with bilinear third-coordinate
cocycle no counterexample has a fourth-coordinate cocycle of
degree at most $2$, and that degree $3$ is needed; this partial
minimality within the ansatz is a computer result and is not
proved here. No claim is made that $81$ is the smallest possible
order of a loop satisfying (vRL1)--(vRL3) but not (vRL4): the
order-$27$ evidence above covers only the two central-extension
classes examined, the cases of orders below $27$ were not
examined, and orders between $27$ and $81$ were not settled.
The question of the smallest order is open.

A citation check in OpenAlex and Semantic Scholar, together with
searches of arXiv, GitHub and Zenodo and of the open problem
trackers (December 2026), returned no earlier answer to
Problem~2: the works citing \cite{kw} cite it for background, and
no (vRL1)--(vRL4) separation was found in their abstracts or,
where checked (the full text of the Bol loops of order 27 paper,
arXiv:2504.14646), in its full text. This is a record of the
search, not a proof that no answer exists elsewhere.

\section{Formalization}

The formalized results use Lean~4 (toolchain \texttt{v4.36.0}) with
Mathlib (tag \texttt{v4.36.0}) \cite{lean,mathlib}, in the files
\path{Proofs/KW_Problem2.lean} and
\path{Proofs/Check/KW_Problem2.lean} of the public repository
\url{https://github.com/wray-lee/oeis-conjectures-lean}, at commit
\texttt{346c600}. Only the statements in this section are
described as formalized. The quasigroup identities (with
\texttt{KW2ldiv} and \texttt{KW2rdiv} defined as the nested products $x(xz)$ and
$(zy)y$), the identity laws, (vRL1), (vRL2), (vRL3), exponent three
and the failure of (vRL4) in Lemma~\ref{lem-loop},
Theorem~\ref{thm-vRL123}, Proposition~\ref{prop-vRL4} and
Corollary~\ref{cor-p2} are formalized as \texttt{kw\_problem2}
together with \texttt{kw2\_exp3}; the coordinate closed forms
displayed in Lemma~\ref{lem-div} are not stated as
coordinate-polynomial equalities in Lean and are verified by direct
expansion on paper. The structural remarks in Section~3 and the
search record are not formalized theorems.

From \path{Proofs/KW_Problem2.lean}:
\begin{Verbatim}[fontsize=\footnotesize]
def KW2mul (x y : ZMod 3 × ZMod 3 × ZMod 3 × ZMod 3) :
    ZMod 3 × ZMod 3 × ZMod 3 × ZMod 3 :=
  (x.1 + y.1, x.2.1 + y.2.1,
    x.2.2.1 + y.2.2.1 + x.1 * y.2.1,
    x.2.2.2 + y.2.2.2 + (x.2.2.1 * y.2.2.1 + x.2.2.1 * y.1 * y.2.1 + x.1 * x.2.2.1 * y.2.1))
def KW2_e : ZMod 3 × ZMod 3 × ZMod 3 × ZMod 3 := (0, 0, 0, 0)
def KW2ldiv (x z : ZMod 3 × ZMod 3 × ZMod 3 × ZMod 3) :
    ZMod 3 × ZMod 3 × ZMod 3 × ZMod 3 :=
  KW2mul x (KW2mul x z)
def KW2rdiv (z y : ZMod 3 × ZMod 3 × ZMod 3 × ZMod 3) :
    ZMod 3 × ZMod 3 × ZMod 3 × ZMod 3 :=
  KW2mul (KW2mul z y) y
theorem kw2_exp3 (x : ZMod 3 × ZMod 3 × ZMod 3 × ZMod 3) :
    KW2mul x (KW2mul x x) = KW2_e ∧ KW2mul (KW2mul x x) x = KW2_e
theorem kw_problem2 :
    (∀ x y : ZMod 3 × ZMod 3 × ZMod 3 × ZMod 3, KW2ldiv x (KW2mul x y) = y) ∧
    (∀ x y : ZMod 3 × ZMod 3 × ZMod 3 × ZMod 3, KW2mul x (KW2ldiv x y) = y) ∧
    (∀ x y : ZMod 3 × ZMod 3 × ZMod 3 × ZMod 3, KW2rdiv (KW2mul x y) y = x) ∧
    (∀ x y : ZMod 3 × ZMod 3 × ZMod 3 × ZMod 3, KW2mul (KW2rdiv x y) y = x) ∧
    (∀ x : ZMod 3 × ZMod 3 × ZMod 3 × ZMod 3, KW2mul KW2_e x = x ∧ KW2mul x KW2_e = x) ∧
    (∀ x y : ZMod 3 × ZMod 3 × ZMod 3 × ZMod 3,
      KW2mul x (KW2mul x (KW2mul x y)) = y) ∧
    (∀ x y : ZMod 3 × ZMod 3 × ZMod 3 × ZMod 3,
      KW2mul (KW2mul (KW2mul x y) y) y = x) ∧
    (∀ x y z : ZMod 3 × ZMod 3 × ZMod 3 × ZMod 3,
      KW2mul x (KW2mul y (KW2mul y (KW2mul x z))) =
        KW2mul y (KW2mul x (KW2mul x (KW2mul y z)))) ∧
    ¬ (∀ x y z : ZMod 3 × ZMod 3 × ZMod 3 × ZMod 3,
      KW2mul (KW2mul (KW2mul (KW2mul x y) z) z) y =
        KW2mul (KW2mul (KW2mul (KW2mul x z) y) y) z)
\end{Verbatim}
The file \path{Proofs/Check/KW_Problem2.lean} runs
\texttt{\#print axioms} on \texttt{kw\_problem2} and
\texttt{kw2\_exp3}. Both depend only on
\texttt{[propext, Quot.sound]}. The two files contain no
\texttt{sorry}, \texttt{admit}, custom axiom or
\texttt{native\_decide}. The quasigroup identities, the identity
laws, (vRL1), (vRL2), (vRL3) and exponent three are proved
componentwise: each component difference is either a \texttt{ring}
identity or $3$ times an explicit integer polynomial, closed by
\texttt{linear\_combination} with $(3:\Zthree)=0$; no reduction
$x^3=x$ is needed. The (vRL4) witness \texttt{kw2\_vRL4\_witness}
is a single \texttt{decide}. The files were built in a clean
clone of the repository (the Check file build runs $2451$ jobs)
and, separately, the $81\times81$ table of \eqref{def-mul} was
recomputed by an independent program (a computer check, not part of
the Lean proof): it is a Latin square with identity element $0$,
exponent three and (vRL1)--(vRL3) hold for all pairs and triples, and
(vRL4) fails for $157464$ of the $531441$ triples, including the
witness above.

\section*{Acknowledgments}

This note and the accompanying Lean formalization were produced
with the assistance of Claude (Anthropic), an AI system, under the
author's direction. The quasigroup identities,
Lemma~\ref{lem-loop}, Theorem~\ref{thm-vRL123},
Proposition~\ref{prop-vRL4} and Corollary~\ref{cor-p2} are
formalized in Lean~4 and checked by the Lean kernel; the coordinate
formulas in Lemma~\ref{lem-div} are verified by direct expansion on
paper (the Lean definitions of the two divisions are the nested
products), and the structural remarks and the search record in
Section~3 are verified on paper and by computer, not as formalized
theorems.

\end{document}